\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=23mm,headheight=14pt,headsep=10mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage[table]{xcolor}
\usepackage{microtype,booktabs,fancyhdr,titlesec,enumitem}
\definecolor{ink}{HTML}{162E43}
\definecolor{sea}{HTML}{06645D}
\definecolor{muted}{HTML}{526778}
\usepackage[colorlinks=true,allcolors=sea,pdftitle={A prime divisor of TREE(n) + 8 and 95 consecutive composites},pdfauthor={Geir Barstein},pdfsubject={Number theory and finite rooted trees}]{hyperref}
\setlist{nosep,leftmargin=1.5em}
\titleformat{\section}{\sffamily\Large\bfseries\color{ink}}{\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{7pt}{5pt}
\newcommand{\sub}[1]{\par\smallskip{\large\bfseries\color{sea}#1}\par\nobreak}
\newcommand{\TREE}{\operatorname{TREE}}
\newcommand{\ID}[1]{\texttt{#1}}
\newcommand{\cert}[1]{\par{\raggedright\footnotesize\color{muted}\textsf{Lean}\quad #1\par}}
\newcommand{\Pval}{38\,704\,130\,033}
\newtheoremstyle{note}{4pt}{4pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{note}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\title{A prime divisor of TREE(n) + 8 and 95 consecutive composites}
\author{Geir Barstein}
\date{19 December 2026}
\makeatletter
\renewcommand{\maketitle}{%
  {\sffamily\bfseries\color{ink}\fontsize{23}{26}\selectfont
  A prime divisor of $\TREE(n)+8$\\[1pt]and 95 consecutive composites\par}
  {\large\bfseries\color{sea}\@author\par}
  {\color{sea}\rule{\linewidth}{1.1pt}\par}}
\makeatother
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\maketitle
\begin{abstract}
Using the proposed tower characterization of Friedman's TREE function, we prove compositeness for 197 of the 201 shifts $\TREE(n)+c$ with $-100\le c\le100$, uniformly for finite $n\ge3$. In particular,
\[
 \boxed{\quad P=\Pval,\qquad P\parallel\TREE(n)+8.\quad}
\]
The prime $P$ divides the shifted value exactly once. A second prime divisor exceeds $10^{70}$. For each fixed $k$, almost every nonnegative shift gives at least $k$ distinct proper prime divisors for every palette of size at least three. The shifts $-74,-64,-52,44$ remain undecided here.
\end{abstract}

\sub{The input and the main result}
Wojowu \cite{W} asked about small shifts of $T_n=\TREE(n)$. This is the maximum length of a bad sequence of finite nonempty rooted unordered trees on $n$ colours. At turn $j\ge1$ the tree has at most $j$ vertices. No earlier tree admits an injective map into a later one preserving colours and all binary meets. The root may move. For $n\ge3$ we use the proposed characterization \cite{B}
\[
 b_0=2,\qquad b_{i+1}=2^{b_i},\qquad
 T_n=4b_{h(n)-3}-1,\qquad h(n)\ge b_{250}+3.
\]
For the individual divisor results the only input is the weaker condition
\begin{equation}\tag{H}\label{H}
 T=4b_{w-3}-1\quad\text{for some integer }w\ge b_{250}.
\end{equation}
The Lean application discharges (H) from the earlier unrestricted maximum theorem.
\begin{thm}\label{main}
Under \eqref{H}, $T+8=PQ$ with $P$ prime, $Q>1$ and $Q\equiv26\,473\,189\,289\pmod P$. Every $T+c$ with $-100\le c\le100$ outside $\{-74,-64,-52,44\}$ is composite. In particular, every integer in $[T-51,T+43]$ is composite.
\end{thm}

\sub{A nine-step certificate for the divisor}\phantomsection\label{chain}
Start with $r_1=0$ and work upwards. For each pair $(m,d)$ check $2^{256+d}\equiv2^{256}\pmod m$ and compute $r_m=2^{256d+r_d}\bmod m$. By multiplication, the period works from exponent 256 onwards. For a chain of length $s$ ending at 1, induction gives $b_i\equiv r_m\pmod m$ for $i\ge s+8$, since $b_i\ge2^{i+1}$. The third column records the residue at the start of each period.
\begin{center}\small
\begin{tabular*}{.94\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
$m$ & $d$ & $2^{256}\bmod m$ & $r_m$\\ \midrule
38\,704\,130\,033&38\,704\,130\,032&3\,216\,689\,559&29\,028\,097\,523\\
38\,704\,130\,032&2\,384\,937\,520&17\,271\,555\,200&35\,567\,225\,856\\
2\,384\,937\,520&101\,918\,304&2\,227\,851\,376&1\,485\,221\,936\\
101\,918\,304&2\,108\,232&85\,374\,016&39\,126\,976\\
2\,108\,232&145\,728&1\,940\,920&1\,762\,000\\
145\,728&1\,320&78\,208&103\,552\\
1\,320&80&856&856\\
80&4&16&16\\
4&1&0&0\\ \bottomrule
\end{tabular*}
\end{center}
Thus $4r_P+7=116\,112\,390\,099=3P$. In particular $P\mid T+8$ under (H). The size bound $T\ge 2^{200}$ makes this a proper divisor. No information about the exact value of $h(3)$ is needed.

\newpage
\section{Checking the window}
\textbf{Primality of $P$.} Put $q=34\,070\,537$. Trial division through $\lfloor\sqrt q\rfloor$ verifies primality of $q$. Repeated squaring and the Euclidean algorithm give
\[
 2^{71q}\equiv1\pmod P,\qquad \gcd(2^{71}-1,P)=1.
\]
For any prime $\ell\mid P$, the order of $2^{71}$ modulo $\ell$ is therefore $q$. Thus $\ell>q>\sqrt P$, which proves primality. The formal proof uses the gcd of two periods in place of a group order calculation.

\textbf{Multiplicity.} The same period check with initial modulus $P^2$ and the following successive periods gives $b_{w-3}\bmod P^2=1\,005\,160\,280\,963\,105\,994\,677$.
\[
\begin{gathered}
1\,498\,009\,681\,572\,668\,451\,056,\quad92\,306\,931\,892\,275\,600\,640,\quad
243\,068\,787\,184\,366\,080,\\
214\,867\,429\,878\,528,\quad460\,842\,649\,344,\quad865\,624\,320,\quad
1\,568\,160,\quad23\,760,\quad720,\quad24,\quad2,\quad1 .
\end{gathered}
\]
Hence $(T+8)\bmod P^2=P\cdot26\,473\,189\,289$, giving the asserted cofactor residue and exact multiplicity.

\sub{Thirty-eight congruences}
Each row gives a prime $p$, the residue $r=b_{w-3}\bmod p$, and the unique class $c\equiv1-4r\pmod p$ that it covers. The final column counts offsets in $[-100,100]$ assigned to the first applicable row, reading down the left column and then the right. All period chains are in \ID{anc/window.csv}.
\begin{center}
{\sffamily\small
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.04}
\newcolumntype{Y}[1]{>{\raggedleft\arraybackslash}p{#1}}
\begin{tabular}{Y{.131\linewidth}Y{.130\linewidth}Y{.096\linewidth}Y{.043\linewidth}@{\hspace{15pt}}Y{.131\linewidth}Y{.130\linewidth}Y{.096\linewidth}Y{.043\linewidth}}
\toprule
$p$ & $r$ & $c\bmod p$ & Hits & $p$ & $r$ & $c\bmod p$ & Hits\\
\midrule
\rowcolor{sea!6}2&0&\textcolor{sea}{\textbf{1}}&100&479&365&\textcolor{sea}{\textbf{457}}&1\\
3&1&\textcolor{sea}{\textbf{0}}&33&521&411&\textcolor{sea}{\textbf{441}}&1\\
\rowcolor{sea!6}5&1&\textcolor{sea}{\textbf{2}}&14&659&169&\textcolor{sea}{\textbf{643}}&1\\
7&2&\textcolor{sea}{\textbf{0}}&8&829&618&\textcolor{sea}{\textbf{16}}&1\\
\rowcolor{sea!6}11&9&\textcolor{sea}{\textbf{9}}&5&1\,933&481&\textcolor{sea}{\textbf{10}}&1\\
13&3&\textcolor{sea}{\textbf{2}}&3&11\,959&8\,993&\textcolor{sea}{\textbf{11\,865}}&1\\
\rowcolor{sea!6}17&1&\textcolor{sea}{\textbf{14}}&1&13\,877&3\,491&\textcolor{sea}{\textbf{13\,791}}&1\\
19&5&\textcolor{sea}{\textbf{0}}&2&18\,413&13\,793&\textcolor{sea}{\textbf{68}}&1\\
\rowcolor{sea!6}23&6&\textcolor{sea}{\textbf{0}}&2&22\,669&17\,010&\textcolor{sea}{\textbf{22\,637}}&1\\
31&2&\textcolor{sea}{\textbf{24}}&1&23\,203&5\,776&\textcolor{sea}{\textbf{100}}&1\\
\rowcolor{sea!6}47&17&\textcolor{sea}{\textbf{27}}&1&37\,847&28\,388&\textcolor{sea}{\textbf{37\,837}}&1\\
61&22&\textcolor{sea}{\textbf{35}}&1&43\,517&32\,616&\textcolor{sea}{\textbf{88}}&1\\
\rowcolor{sea!6}71&3&\textcolor{sea}{\textbf{60}}&1&46\,901&11\,719&\textcolor{sea}{\textbf{26}}&1\\
79&45&\textcolor{sea}{\textbf{58}}&1&51\,361&12\,817&\textcolor{sea}{\textbf{94}}&1\\
\rowcolor{sea!6}149&29&\textcolor{sea}{\textbf{34}}&1&108\,929&27\,248&\textcolor{sea}{\textbf{108\,867}}&1\\
223&66&\textcolor{sea}{\textbf{183}}&1&149\,921&112\,431&\textcolor{sea}{\textbf{40}}&1\\
\rowcolor{sea!6}271&67&\textcolor{sea}{\textbf{4}}&1&151\,499&37\,886&\textcolor{sea}{\textbf{151\,455}}&1\\
311&242&\textcolor{sea}{\textbf{277}}&1&41\,424\,373&10\,356\,081&\textcolor{sea}{\textbf{50}}&1\\
\rowcolor{sea!6}379&96&\textcolor{sea}{\textbf{375}}&1&38\,704\,130\,033&29\,028\,097\,523&\textcolor{sea}{\textbf{8}}&1\\
\bottomrule
\end{tabular}}
\end{center}
There are 196 assignments before the last row. The final row supplies $+8$. For example $r=9$ at $p=11$ gives $c\equiv9\pmod{11}$, confirming Wojowu's proposed factor of $T-2$. The four omissions are precisely those in Theorem~\ref{main}. Lean checks the prime witnesses and coverage. The first-hit assignments are computational.
\cert{\ID{EightPrime.lean}, \ID{Eight.lean}, \ID{Small.lean}. See \ID{Eight.treeWindow} for $T_n$.}

\newpage
\section{How quickly do residues settle?}
For clarity, the height here is the subscript of $b_i$, so the tower has $i+1$ copies of 2. Eventual constancy is classical \cite{SS,R}. We give a direct sufficient threshold and a separate rule for a repeated residue. Neither requires factoring the modulus.

\begin{thm}\label{stable}
For every $m\ge1$, $b_i\equiv b_j\pmod m$ whenever $i,j\ge\lfloor\log_2 m\rfloor$.
\end{thm}
\begin{proof}
For $m\ge2$ there are $a\le\lfloor m/2\rfloor$ and $1\le q\le\lfloor m/2\rfloor$ with $2^{a+2q}\equiv2^a\pmod m$. Indeed, consider the first $1+\lfloor m/2\rfloor$ powers starting at $2^0$. A zero gives a period immediately. Otherwise two agree up to sign. If $2^{a+q}\equiv\pm2^a$, apply that same sign twice.

Put $u_i=b_i/2$. We prove by induction on $k$ that $u_i\bmod m$ is constant from $i=k$ when $1\le m<2^{k+1}$. For $k=0$ only $m=1$ occurs. In the induction step assume $m<2^{k+2}$, $m>1$, and take $a,q$ as above. Then $q<2^{k+1}$. For $i,j\ge k$ the induction hypothesis gives $b_i-1\equiv b_j-1\pmod{2q}$. Both exponents are at least $a$, since $b_i\ge2^{i+1}$. Thus $u_{i+1}=2^{b_i-1}$ and $u_{j+1}$ agree modulo $m$. Multiplying by two gives the result.
\end{proof}

\begin{lem}\label{repeat}
Let $x_0=0$, $x_{i+1}=a^{x_i}$ for an integer $a\ge1$. For $i<j\le k$,
\[
             x_j-x_i\ \mid\ x_k-x_j .
\]
Consequently, every residue that occurs twice persists from the second occurrence onward.
\end{lem}
\begin{proof}
For $i=0$, $x_j$ divides $x_k$ since both are powers of $a$ with nondecreasing exponents. For the induction step put $u=x_{i-1}$, $v=x_{j-1}$, $z=x_{k-1}$. The induction hypothesis gives $v-u\mid z-v$. Thus $z=v+t(v-u)$ with $t\ge0$. Telescoping $a^z-a^v$ in steps of $v-u$ gives a sum of multiples of $a^v-a^u$, including the zero case. The binary sequence satisfies $b_i=x_{i+2}$.
\end{proof}

\textbf{A trap.} The first occurrence need not persist. Modulo $31$, $b_0$ and $b_3$ both equal $2$, while $b_2$ equals $16$. Delays are unbounded even for odd moduli. For $j\ge2$, take $m=(b_j-2)/2$. Then $m$ is odd, $b_0\equiv b_j$, and $0<b_k-2<m$ for $0<k<j$.

\sub{The exact threshold for the new divisor}
\begin{prop}\label{threshold}
$P\mid 4b_i+7$ if and only if $i\ge9$.
\end{prop}
For $i=0,1,2,3$, use $2,4,16,65536$ directly. To check indices $4$ through $10$, take the first $i-3$ rows on page~\pageref{chain} and start the return calculation at $b_3=65536$ reduced modulo the last $d$. Each exponent being reduced is at least 256. The residues of $b_i$ modulo $P$, in order, are
\[
\begin{gathered}
38\,575\,292\,061,\quad 2\,303\,624\,435,\quad26\,145\,642\,180,\quad28\,806\,626\,826,\\
16\,575\,350\,937,\quad29\,028\,097\,523,\quad29\,028\,097\,523 .
\end{gathered}
\]
Only the last two work. Lemma~\ref{repeat} concludes the proof.
The threshold $9$ is smaller than the uniform bound of Theorem~\ref{stable}. Thus $P$ already divides $(4b_i-1)+8$ for towers far below the proposed height of $\TREE(3)$.

\cert{\ID{Sharp.stable\_log}, \ID{Repeat.extended\_dvd}, \ID{Eight.exactIndex}.}

\newpage
\section{Prime powers and the cofactor at +8}
The factor $P$ comes from a finite search. A separate argument bounds the entire contribution of small primes. It uses the relation between the exponent and the preceding tower.

\begin{lem}\label{lift}
Write $u=b_i$, $X=4\cdot 2^u$, and let $p$ be an odd prime dividing $X+7$. Choose $0<L<p$ with $2^L\equiv1\pmod p$. For $r\ge1$ suppose $u\equiv2^u\pmod{p^{r-1}}$. Then
\[
  p^r\mid X+7 \quad\Longleftrightarrow\quad
        2401^L\equiv2^L\pmod{p^r}.
\]
\end{lem}
\begin{proof}
One may take $L=p-1$. The base case follows from $X\equiv-7\pmod p$ and $2^L\equiv1\pmod p$. For the induction step either side implies $p^{r-1}\mid X+7$, by induction on the right. Thus $p^{r-1}\mid 4u+7$. Raising $2^L$ to successive $p$th powers gives $2^{Lp^{r-1}}\equiv1\pmod{p^r}$. Hence
\[
 X^{4L}=2^{L(4u+8)}\equiv 2^L\pmod{p^r}.
\]
The geometric quotient of $X^{4L}-(-7)^{4L}$ by $X+7$ is congruent to $4L X^{4L-1}$ modulo $p$. This is a unit since $p$ is odd, $p\nmid L$ and $X$ is a power of two. The conclusion follows from $7^4=2401$.
\end{proof}

\begin{thm}\label{big}
If $B\ge2$ and $i\ge12B$, every prime power $p^r\mid4b_{i+1}+7$ with $p\le B$ satisfies $p^r\le2^{12B}$. There is a prime divisor larger than $B$. In particular under \eqref{H}, $T+8$ has a second, proper prime divisor greater than $10^{70}$.
\end{thm}
\begin{proof}
Induct on $r$, starting at zero. The preceding power is at most $2^{12B}$, so Theorem~\ref{stable} gives the adjacent congruence required in Lemma~\ref{lift}. Now $p^r$ divides the positive integer $2401^L-2^L<2^{12B}$. If all primes were at most $B$, their entire product with multiplicities would be at most $2^{12B^2}$. But $12B^2\le 2^{4+2B}\le 2^{i+1}\le b_i$, so $2^{12B^2}\le b_{i+1}$. This contradicts the size of $4b_{i+1}+7$. Take $i=w-4$ and $B=10^{70}$, allowed by $w\ge b_{250}\ge2^{251}$. Properness follows from Theorem~\ref{main}.
\end{proof}

\sub{Two independent restrictions}
For any divisor $m>1$ of $T+8=2^E+7$ we have $2^{2E}\equiv49\pmod m$. If $2^A49^B<m$, every positive period of $2$ modulo $m$ is at least $(A+1)(B+1)$. Indeed all the distinct integers $2^a49^b$ with $0\le a\le A$, $0\le b\le B$ are below $m$ and lie in the cyclic subgroup generated by $2$. Also, the computation on page~\pageref{exponent} shows that $-7$ must be a nonzero $20\,120\,166$th power modulo each prime divisor.

\textbf{An infinite progression.} With $Q$ as in Theorem~\ref{main}, $T+(8+tP)=P(Q+t)$ is composite for all integers $t\ge0$. Its multiplicity at $P$ is at least two exactly when
\[
     t\equiv 12\,230\,940\,744\pmod P.
\]
This follows by subtracting the cofactor residue from $P$. In particular $T+8$ itself cannot be a perfect power of exponent greater than one.

\textbf{Scope.} Theorem~\ref{big} gives an explicit bound in the tower index. Stewart \cite{S} discusses much stronger eventual estimates in the exponent for nondegenerate binary recurrences. The point here is the short proof with a specified threshold and a direct application to the TREE cofactor.
\cert{\ID{Lift.tower\_criterion}, \ID{Largest.large\_prime}, \ID{Eight.secondPrime}, \ID{EightFurther.lean}, \ID{Families.lean}.}

\newpage
\section{Common factors and the density of shifts}
Set $I_n=h(n)-3$ and $D=T_4-T_3>0$. We now use the growth of the palette clocks in addition to the individual formula (H).
\begin{prop}\label{global}
For every integer $c$ and every $m\ge1$,
\[
 m\mid T_n+c\ \text{for every } n\ge3
 \quad\Longleftrightarrow\quad
 m\mid\gcd(|T_3+c|,D).
\]
Every positive integer at most $2^{I_3}$ divides $D$.
\end{prop}
Indeed, the $I_n$ strictly increase. Lemma~\ref{repeat} gives $T_j-T_i\mid T_k-T_j$ for $3\le i<j\le k$, by cancelling the same factor four in both differences. Apply this to $3,4,k$ and subtract. The last assertion follows from Theorem~\ref{stable}. Thus the progression $c=1-T_3+tD$ has no common divisor greater than one across all palettes.

\begin{prop}\label{layers}
Fix $|c|\le100\,000$, let $S_n=T_n+c$ and $G_n=\gcd(S_n,S_{n+1})$. For $3\le n<j$ we have
\[
 \gcd(S_n,S_j)=G_n,\qquad G_n\mid G_j,\qquad
 \gcd(S_n/G_n,S_j/G_j)=1.
\]
\end{prop}
\begin{proof}
The extra inequality is $I_{n+1}\ge T_n-2$. In the opening reduction of \cite{B}, the clock for the next palette first maximizes a legal tail from turn 2 with moves purely of a designated colour forbidden. An optimal smaller game after its opening singleton has $T_n-1$ moves. Embed it by omitting the designated colour. Its next turn is $T_n+1$. The two subsequent maxima only increase that clock, so $h(n+1)\ge T_n+1$. This reuse of the opening argument is checked in \ID{History.lean}.

By (H), $0<S_n\le2^{T_n-2}$. Theorem~\ref{stable} applied modulo $S_n$ makes all later $S_j$ congruent, proving the gcd identity and then the divisibility chain. If $d$ divides both quotients then $dG_n$ divides $S_n$ and $S_j$, forcing $d=1$.
\end{proof}

\begin{thm}\label{density}
For each fixed $k\ge1$, the nonnegative shifts $c$ for which \emph{every} $T_n+c$, $n\ge3$, has at least $k$ distinct proper prime divisors have natural density one. Given $\varepsilon>0$, a finite set of primes suffices outside at most $\varepsilon N$ exceptions in $[0,N)$ for every sufficiently large $N$. The primes chosen may vary with $c$ and $n$.
\end{thm}
\begin{proof}
The proof works for any natural sequence eventually constant modulo each positive integer. For a fixed modulus $m$ the shifts avoiding its prime factors in one translate occupy at most $(N/m+1)\varphi(m)$ positions. Even excluding primes already used, we can make $\varphi(m)/m$ arbitrarily small. Indeed, for a fixed product $M$ of forbidden primes, take $m$ a product of $Mt+1$ for $1\le t\le H$. For each such divisor $d$, the gcd class $\gcd(x,m)=d$ has size $\varphi(m/d)\ge\varphi(m)/d$. Sum these disjoint classes and use divergence of $\sum_t1/(Mt+1)$.

Choose $m$ with ratio below $\varepsilon/(4k)$. Beyond a fixed index the sequence gives just one translate modulo $m$. For the finitely many earlier terms choose another modulus with ratio below $\varepsilon/(4k)$ divided by their number, skipping this step if there are none. Repeat $k$ times with disjoint prime sets. Discard the finitely many shifts at most the largest prime used, ensuring properness. A union bound proves the claim. For TREE use Theorem~\ref{stable} and the strict increase of $I_n$.
\end{proof}
The quantifier order matters. Theorem~\ref{density} gives a separate density-one set for each $k$. It does not supply a single shift with infinitely many factors of $T_3+c$, or imply density one for shifts with a prime common to all palettes.

\cert{\ID{Common.lean}, \ID{History.lean}, \ID{Density.lean}, \ID{TreeDensity.lean}.}

\newpage
\section{Other offsets and the numerical evidence}
\sub{Symbolic families}\phantomsection\label{exponent}
In (H), $T+1=2^E$ with $E=2+b_{w-4}$. Reduction modulo $1\,327\,930\,956$ by the period method gives $b_{w-4}\equiv623\,725\,144$. Thus
\[
 E=20\,120\,166(66t+31),\qquad
 20\,120\,166=2\cdot3^2\cdot11\cdot307\cdot331.
\]
In particular $T+1=x^3=y^2$ with $x,y>1$. Every $c=1+a^3$ for $a\ge1$ gives a proper factor $x+a$ by the sum of cubes. For $c=1-a^2$ with $a\ge1$ and $(a+2)^2\le T+1$, one has the proper factorization $(y-a)(y+a)$. These are elementary consequences. The negative family has an explicit size restriction.

\textbf{The five initial survivors.} For each $c\in\{-74,-64,-52,8,44\}$ the shifted value is not a perfect $d$th power for any $2\le d\le101$. For each prime exponent $e\le101$ the file \ID{anc/powers.csv} supplies a modulus for which none of the five residues is an $e$th power. For example, the five residues modulo 37 are $35,8,20,6,5$, all nonsquares. Checking every base residue and then a prime divisor of $d$ proves the assertion. For $+8$, the simple prime factor excludes every exponent $d>1$. In the wider literature the cases $+8,+44$ also fit the Lebesgue--Nagell classification \cite{BMS}. No part of our formal proofs depends on that classification.

\sub{Three computations and their limits}
\begin{center}\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}
\toprule
Radius & Prime cutoff & Primes scanned & Shifts hit & No hit\\ \midrule
100 & $10^8$ & 5\,761\,455 &196&5\\
100\,000 & $10^8$ & 5\,761\,455 &193\,907&6\,094\\
100\,000 & $2^{32}-1$ & 203\,280\,221 &194\,961&5\,040\\
100\,000 & $5\cdot10^{10}$ & 2\,119\,654\,578 &195\,455&4\,546\\ \bottomrule
\end{tabular*}
\end{center}
Two independent C++ implementations agreed on all 20\,001 entries through radius $10\,000$ at the first cutoff. One works by prime-power reconstruction, the other by splitting off the binary part. The latter also supports the larger scan. A separate Python check used full totients, verified primality by trial division and reconstructed the table from the listed progressions. Lean verifies the 8\,372 progressions as proper-divisor certificates. Counts, minimality and absence through a cutoff are computational observations. A zero in the table makes no assertion of primality.

At the initial cutoff the five offsets without a hit were exactly $-74,-64,-52,8,44$. The largest assigned prime for the other 196 was $41\,424\,373$, at $c=50$. At the final cutoff only the four in Theorem~\ref{main} were left in this interval. Among the 20\,001 shifts of radius $10\,000$, the hit count rose from $19\,395$ to $19\,558$.

\textbf{Outlook.} No strong primality conjecture for an individual unresolved shift follows from this evidence. In particular a factor first found above $38$ billion changes the original short list. Models for unrestricted exponents in $2^m+7$ \cite{GG} cannot be applied directly to the sparse TREE exponents. The density theorem likewise gives no decision about a named shift. A natural next question is whether any of the four remaining shifts has a common divisor in the sense of Proposition~\ref{global}.

\smallskip
\textbf{Provenance and review.} Geir Barstein directed this investigation and supplied the initial computational finding through $10^8$. OpenAI Codex independently reproduced the computation, extended the search, developed the arguments and Lean proofs, and drafted and revised the manuscript. The earlier TREE development and its provenance are described in \cite{B}. Independent human mathematical review and historical priority assessment remain open.

\newpage
\section{Verification guide and references}
\sub{A short independent check}
Run \ID{anc/eight.py} with Python 3.9 or later and assertions enabled. The first assertion verifies primality of $P$ by trial division. The two chains require no assumption about their entries being prime. The following is the complete script.
\begingroup\fontsize{9.5}{10.6}\selectfont
\begin{verbatim}
from math import isqrt
P = 38704130033
assert all(P % j for j in range(2, isqrt(P) + 1))

def residue(chain):
    assert chain[-1] == 1
    r = 0
    for m, d in reversed(list(zip(chain, chain[1:]))):
        assert m > 0 and d > 0
        assert pow(2, 256+d, m) == pow(2, 256, m)
        r = pow(2, r+256*d, m)
    return r

b = residue([P, P-1, 2384937520, 101918304, 2108232,
             145728, 1320, 80, 4, 1])
z = residue([P*P, 1498009681572668451056, 92306931892275600640,
             243068787184366080, 214867429878528, 460842649344,
             865624320, 1568160, 23760, 720, 24, 2, 1])
assert 4*b + 7 == 3*P
assert (4*z + 7) % (P*P) == 26473189289*P
\end{verbatim}
\endgroup
\sub{Reproducibility and formal scope}
\textbf{\href{https://tree-shifts-barstein.barstein.chatgpt.site/tree-shifts-lean-v1.zip}{Download the complete Lean 4.19.0 reproducibility package (ZIP, version 1).}}
\par{\footnotesize\url{https://tree-shifts-barstein.barstein.chatgpt.site/tree-shifts-lean-v1.zip}}\par
{\footnotesize SHA-256\quad\texttt{4b397d187a84c26c8a477f563d66f0a4211304057acb335e14319ac83c30f540}}\par
\begingroup\small\raggedright
The root \ID{README.md} explains how to build \ID{AuditShifts.lean} and \ID{EightFurther.lean}. The archive includes the earlier TREE sources, C++ searches and logs. The theorem \ID{AllTreeArithmetic.\allowbreak orderIdentity} discharges (H). The palette results additionally use strict height growth and the opening argument. The elementary density and large-prime proofs are included.

A clean project rebuild reused pinned library objects and the same Lean kernel. The reported axioms are limited to \ID{propext}, \ID{Classical.choice} and \ID{Quot.sound}. The negative controls were rejected. Run \ID{python3 -B check.py} in \ID{anc/} to verify the computational certificates. Search counts, minimality, absence of factors through a cutoff and literature comparisons lie outside the Lean verification.

\par\endgroup
\begingroup\fontsize{9.5}{11.2}\selectfont
\renewcommand{\refname}{References}

\endgroup

\begin{thebibliography}{BMS}
\setlength{\itemsep}{2pt}
\bibitem{B} G. Barstein, \href{https://hexagonmath.org/2612.03285v1}{\emph{The Arithmetic Structure of Friedman's TREE Function}}, Hexagon 2612.03285v1 (2026), Theorem 1.1 and \S8. \href{https://tree-arithmetic-barstein.barstein.chatgpt.site/}{Companion sources}.
\bibitem{W} Wojowu, \href{https://mathoverflow.net/a/519780}{answer to P.-A. Simon, \emph{Primality of the TREE function}}, MathOverflow 519780 (2026).
\bibitem{SS} D. B. Shapiro and S. D. Shapiro, \href{https://math.colgate.edu/~integers/h23/h23.pdf}{\emph{Iterated exponents in number theory}}, Integers \textbf{7} (2007), A23, Corollary 2.11 and \S3.
\bibitem{R} M. Rip\`a, \href{https://arxiv.org/abs/2611.10018}{\emph{Nonconstant Congruence Speeds of Integer Tetration in Non-Squarefree Radices}}, arXiv:2611.10018 (2026), \S3.
\bibitem{GG} J. Grantham and A. Granville, \href{https://arxiv.org/abs/2307.07894}{\emph{Fibonacci primes, primes of the form $2^n-k$ and beyond}}, arXiv:2307.07894, \S\S2 and 6.1.
\bibitem{BMS} Y. Bugeaud, M. Mignotte and S. Siksek, \href{https://arxiv.org/abs/math/0405220}{\emph{Classical and modular approaches to exponential Diophantine equations II. The Lebesgue--Nagell equation}}, arXiv:math/0405220, Theorem 1 and \S16.
\bibitem{S} C. L. Stewart, \href{https://arxiv.org/abs/2206.01275}{\emph{On prime factors of terms of binary recurrence sequences}}, arXiv:2206.01275, introduction, equation (4).
\end{thebibliography}
\end{document}